\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\eps}{\varepsilon}
\newcommand{\cP}{\mathcal P}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Monge solutions for the determinant on the ball in every dimension}}
\title{Monge solutions for the determinant\\on the ball in every dimension}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For every $d\ge 2$ we prove that the maximum of the expected signed
determinant of $d$ uniformly distributed points in the unit ball of
$\R^d$ is attained when all points are Borel functions of the first.
This answers a question of Carlier and Nazaret, including the case
of odd dimension. The main result on the sphere is a density theorem.
Among probability laws on positively oriented orthonormal frames
with each column uniform on the sphere, the laws for which the first
column determines the whole frame form a dense $G_\delta$.
The proof uses oscillation in the first column to concentrate a law
near a graph. A uniform bound for correcting the other marginals
comes from compactness of the square of the equatorial averaging operator.
\end{abstract}

\section{The problem and its reduction to frames}

Write $B$ for the closed unit ball in $\R^d$, $\mu$ for normalized Lebesgue
measure on $B$, and $\Pi_d(\mu)$ for the Borel probability measures on
$B^d$ with every marginal equal to $\mu$. We use the determinant of
the matrix with the indicated columns. Carlier and Nazaret
\cite[Section~6, p.~693]{CN} asked whether the maximum of
\[
 \int_{B^d}\det(x_1,\ldots,x_d)\,d\gamma(x_1,\ldots,x_d),
 \qquad \gamma\in\Pi_d(\mu),
\]
can be attained by a Monge plan, namely
$(\id,T_2,\ldots,T_d)_\#\mu$ for measurable maps $T_i:B\to B$.
Their paper gives a four-dimensional construction. Di Marino,
Gerolin and Nenna \cite[p.~27]{DGN} singled out odd numbers of
marginals as an open case.

\begin{theorem}\label{ball}
For every integer $d\ge 2$ there are Borel maps $T_2,\ldots,T_d:B\to B$
preserving $\mu$ such that, for $\mu$-almost every $x\ne 0$,
\[
 |x|^{-1}\big(x,T_2(x),\ldots,T_d(x)\big)\in\SO(d).
\]
Their Monge plan attains the maximum above, which is $1/2$.
\end{theorem}

Here concentration on a graph means that the graph has full measure.
We impose no condition on the topological support. The positive
orientation in Theorem~\ref{ball} matters for the signed determinant.
Orthogonality, equal lengths and preservation of measure, as listed
in \cite[(33)]{CN}, survive a change of sign of one output column,
which reverses the determinant.

Let $S=S^{d-1}$, let $\sigma$ be uniform probability on $S$, and let
$G=\SO(d)$ with Haar probability $m$. Write $p_i(g)=ge_i$ for the
$i$th column. Endow
\[
 \cP=\{\nu\text{ a Borel probability on }G:
             (p_i)_\#\nu=\sigma\text{ for all }1\le i\le d\}
\]
with the weak topology. A law $\nu\in\cP$ is a \emph{graph over the
first column} if some Borel $s:S\to G$ satisfies $s(p_1(g))=g$
for $\nu$-almost every $g$. Then $s_\#\sigma=\nu$ and
$p_1(s(x))=x$ for $\sigma$-almost every $x$.

\begin{theorem}\label{frames}
For every $d\ge 2$, the graphs over the first column form a dense
$G_\delta$ in $\cP$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{ball} from Theorem~\ref{frames}]
By rotation invariance, $(p_i)_\#m=\sigma$ for every $i$. Thus
$m\in\cP$ and Theorem~\ref{frames} gives a graph law with map $s$.
Put
\[
 T_i(0)=0,\qquad T_i(ru)=r p_i(s(u))\quad (0<r\le1,\ u\in S),\quad 2\le i\le d.
\]
These maps are Borel by continuity of the polar coordinates away
from the origin. The law $\mu$ is the product of
the radius law $d\,r^{d-1}\,\mathrm{d}r$ on $[0,1]$ and $\sigma$ on $S$,
pushed forward by $(r,u)\mapsto ru$. Each $p_i\circ s$ preserves
$\sigma$, so each $T_i$ preserves $\mu$. Almost surely the matrix
in the theorem is $s(u)$, giving determinant $r^d$ before normalization.
For any tuple, Hadamard's inequality and the arithmetic--geometric
mean inequality give
\[
 \det(x_1,\ldots,x_d)\le |\det(x_1,\ldots,x_d)|
 \le \prod_{i=1}^d |x_i|\le \frac1d\sum_{i=1}^d |x_i|^d .
\]
The last expression has integral $d\int_0^1 r^{2d-1}\,\mathrm{d}r=1/2$
under every $\gamma\in\Pi_d(\mu)$. The graph attains equality.
\end{proof}

The same maps also maximize the absolute determinant and satisfy
\cite[(33)]{CN}. In particular $T_2$ answers the separate question in
\cite[p.~693]{CN} about a single norm-preserving, measure-preserving
map orthogonal to its input in dimension three.
If desired, the frame identity can hold at every nonzero input.
Where $p_1(s(u))\ne u$, use instead the reflection in
$(e_1-u)^\perp$ composed on the right with the reflection in
$e_2^\perp$, taking the identity at $u=e_1$. This Borel modification
on a null set sends $e_1$ to $u$ and has positive determinant.

For $d=2$ the first column already determines the frame continuously.
Assume henceforth that $d\ge 3$. The rest of the paper proves
Theorem~\ref{frames}. We will approximate a strictly positive density
by laws under which one can predict the frame from the first column
with arbitrarily small mean square error. To keep the column laws
exact throughout this approximation we first prove two estimates.

\section{Correcting the column laws}

For $h\in C(G)$ let $M_i h$ be its average over frames with $i$th
column prescribed. More precisely, for $H_i=\{k\in G:ke_i=e_i\}$
with Haar probability $dk$, set
\[
 (M_i h)(R e_i)=\int_{H_i} h(Rk)\,dk,\qquad R\in G.
\]
The right hand side is continuous and constant on the cosets $R H_i$ of
$H_i$, hence defines a continuous function on $S$ by compactness.
Integrating in $R$ against $m$ and using right invariance gives
\begin{equation}\label{avg}
 \int_S f\, M_i h\,d\sigma=\int_G (f\circ p_i)h\,dm
 \qquad (f\in C(S)).
\end{equation}
In particular $M_i h$ is the density of $(p_i)_\#(h\,m)$ relative to
$\sigma$. We use real functions unless otherwise indicated.

Write $Y=C(S)^d$ with the maximum of the uniform norms and use
the inner product $\ip{a}{b}=\sum_i\int_S a_i b_i\,d\sigma$.
Define
\[
 M h=(M_i h)_{i=1}^d,\qquad
 Aa=\sum_{i=1}^d a_i\circ p_i,\qquad D=MA:Y\to Y .
\]
By \eqref{avg}, $\ip{a}{Db}=\int_G (Aa)(Ab)\,dm$.
In particular $D$ is symmetric and every $Mh$ is orthogonal to
$\ker D$, since $Da=0$ implies $Aa=0$ in $L^2(m)$ and
$\ip{a}{Mh}=\int_G(Aa)h\,dm$.

\begin{lemma}\label{correction}
There is a constant $C_d<\infty$ such that for every $h\in C(G)$
there is a $q\in C(G)$ with
\[
 Mq=Mh,\qquad \norm{q}_\infty\le C_d\norm{Mh}_Y .
\]
\end{lemma}

\begin{proof}
Let $Ff(y)$ be the uniform average of $f$ on $S\cap y^\perp$.
For $i\ne j$, $M_i(f\circ p_j)=Ff$, since $H_i$ acts transitively
on $S\cap e_i^\perp$. Thus $D=I+K$ where
$(Ka)_i=\sum_{j\ne i}Fa_j$.

\smallskip
\noindent\emph{Compactness.}
The operator $F^2$ has the formula
\begin{equation}\label{square}
 F^2f(y)=\int_S f(z)\frac{c_d}{\sqrt{1-(y\cdot z)^2}}\,d\sigma(z)
\end{equation}
for a positive normalizing constant $c_d$. Indeed, first take $x$
uniform on $S\cap y^\perp$ and then $z$ uniform on $S\cap x^\perp$.
Given $x$, the coordinate $y\cdot z$ has the first-coordinate law
on the unit sphere in $\R^{d-1}$ since $y\in x^\perp$. On the unit
sphere in $\R^k$, $k\ge2$, this law has density proportional to
$(1-t^2)^{(k-3)/2}$ on $(-1,1)$, by the substitution $t=\cos\theta$
in the area element $(\sin\theta)^{k-2}\,d\theta$ after integration
over the other angles. Taking the ratio for $k=d-1$ and $k=d$
gives the kernel in \eqref{square}. Both laws of $z$ being compared
are invariant under rotations fixing $y$, so comparison of this
single coordinate suffices by averaging over those rotations.
Truncating the kernel from above gives continuous kernels, with
the same truncation error in $L^1(d\sigma(z))$ for every $y$.
That error tends to zero, including when $d=3$. Thus $F^2$ is an
operator norm limit of compact operators on $C(S)$, by
Arzel\`a--Ascoli. It follows that $K^2$ is compact on $Y$.

\smallskip
\noindent\emph{Lower bound on the orthogonal complement.}
Let $E$ be the subspace of $Y$ orthogonal to $\ker D$ for our
inner product. It is closed in the uniform norm, and symmetry gives
$D(Y)\subset E$. In particular $D$ and $K=D-I$ preserve $E$.
We claim
\begin{equation}\label{bound}
 \norm{a}_Y\le L_d\norm{Da}_Y\qquad(a\in E)
\end{equation}
for some $L_d<\infty$. Otherwise take $a_n\in E$ of norm one with
$Da_n\to0$. Then $a_n-K^2a_n=(I-K)Da_n\to0$. Compactness gives a
subsequence converging in $Y$ to a unit vector in $E\cap\ker D$,
a contradiction.

\smallskip
\noindent\emph{Surjectivity on $E$.}
We include the short compactness argument. Let $E_n=D^n(E)$
for $n\ge0$. Each $E_n$ is closed by \eqref{bound}, since $D^n$
is bounded below on the Banach space $E$. If $D(E)\ne E$, then
$E_{n+1}$ is a proper subspace of $E_n$ for every $n$, by
injectivity of $D$ on $E$. Take a unit vector $a_n\in E_n$ at
distance at least $1/2$ from $E_{n+1}$ in the norm of $Y$.
Indeed, from any vector in $E_n\setminus E_{n+1}$ subtract a vector
in $E_{n+1}$ within twice the distance to this subspace and
normalize the difference. Since $K$ preserves every $E_n$, we have
\[
 a_n-K^2a_n=(I-K)Da_n\in E_{n+1},
 \qquad K^2a_j\in E_{n+1}\quad(j>n).
\]
Thus $\norm{K^2a_n-K^2a_j}_Y\ge1/2$ for $j>n$, contradicting
compactness. This proves $D(E)=E$. Since $Mh\in E$, choose
$a\in E$ with $Da=Mh$. Then $q=Aa$ works by \eqref{bound}, with
$C_d=dL_d$.
\end{proof}

\section{Oscillation on the other column fibers}

Let $\T=\R/\mathbb Z$ with probability measure $dt$. For $x\in S$
put $t_n(x)=n(x\cdot e_1)\pmod 1$. This phase can be constant on
an equator. To obtain uniform averaging we suppress its contribution
near the equator on which it is constant.

\begin{lemma}\label{oscillation}
Suppose $\chi:S\to[0,1]$ is continuous and vanishes when
$x\cdot e_1=0$. Write $\lambda=\chi\circ p_1$. Given $U\in C(G\times\T)$, define
\[
 U_n(g)=U\big(g,t_n(p_1(g))\big),\qquad
 \overline U(g)=\int_\T U(g,t)\,dt .
\]
Then for each $i\ge2$,
\[
 \norm{M_i(\lambda U_n)-M_i(\lambda\overline U)}_\infty
 \longrightarrow0.
\]
In particular $\int_G\lambda U_n\,dm\to\int_G\lambda\overline U\,dm$.
\end{lemma}

\begin{proof}
Finite sums of functions $h(g)\exp(2\pi\mathrm{i}\ell t)$ with $h$
continuous and $\ell\in\mathbb Z$ are uniformly dense by
Stone--Weierstrass. The zero mode is exact, so for $\ell\ne0$ it
suffices to prove that
\begin{equation}\label{fourier}
 \int_{H_i} \lambda(Rk) h(Rk)
    \exp\big(2\pi\mathrm{i}\ell n(e_1\cdot Rke_1)\big)\,dk
 \longrightarrow 0
\end{equation}
uniformly for $R\in G$. By compactness of $G$ it suffices to prove
this along all sequences $n_j\to\infty$, $R_j\to R$.

Let $a_j,a$ be the orthogonal projections of $R_j^{\mathsf T}e_1$
and $R^{\mathsf T}e_1$ onto $e_i^\perp$. Since $i\ne1$,
$e_1\cdot R_jke_1=a_j\cdot ke_1$. If $a=0$ then
$\lambda(Rk)=0$ for all $k\in H_i$, so $\lambda(R_jk)\to0$
uniformly. Suppose now $a\ne0$ and set $v=a/|a|$. For large $j$,
take $Q_j\in H_i$ sending $v$ to $a_j/|a_j|$ with $Q_j\to I$.
One can rotate through the smaller angle in the plane of these
two vectors, using the identity when they coincide. Replacing $k$
by $Q_jk$ in \eqref{fourier} preserves Haar measure, and the
amplitude converges uniformly to $\lambda(Rk)h(Rk)$. The new
exponential is
\[
 \exp\big(2\pi\mathrm{i}\ell n_j |a_j|(v\cdot ke_1)\big).
\]
Under $dk$, $ke_1$ is uniform on the unit sphere in $e_i^\perp$,
so $v\cdot ke_1$ has a Lebesgue density on $[-1,1]$ by the
coordinate formula in the proof of Lemma~\ref{correction}.
The pushforward under this coordinate of $\lambda(Rk)h(Rk)\,dk$
also has an $L^1$ density, by domination. Since $n_j|a_j|\to\infty$,
the Riemann--Lebesgue lemma gives \eqref{fourier}. Integrating
the result for $i=2$ and using \eqref{avg} proves the last assertion.
\end{proof}

\section{Concentrating a law near a graph}

Use the Frobenius norm $|\cdot|$ on $\R^{d\times d}$, so
$|g|=\sqrt d$ for every $g\in G$. For $\eps>0$ set
\[
 \mathcal U_\eps=
 \left\{\nu\in\cP:
  \inf_{c\in C(S,\R^{d\times d})}
  \int_G |g-c(p_1(g))|^2\,d\nu(g)<\eps\right\}.
\]
The test function $c$ need not take values in $G$. Each $\mathcal U_\eps$
is open in $\cP$ by testing the weak topology against the continuous
integrand for a fixed $c$.

\begin{lemma}\label{density}
For every $\eps>0$, $\mathcal U_\eps$ is dense in $\cP$.
\end{lemma}

\begin{proof}
It suffices to approximate $\rho\,m\in\cP$ with $\rho$ continuous
and strictly positive. Indeed, given $\nu\in\cP$, take $g$ with
law $\nu$ and independently a rotation $R$ with a continuous
probability density $u$ supported in a small neighborhood of the
identity. The law of $Rg$ belongs to $\cP$ since each column law is
rotation invariant. Its density $z\mapsto\int_G u(zg^{-1})\,d\nu(g)$
is continuous. Shrinking the neighborhood gives weak convergence to
$\nu$, and mixing in a vanishing fraction of $m$ ensures strict
positivity.

Fix such a $\rho$, so $M_i\rho=1$ everywhere by continuity and full
support of $\sigma$. We first use an auxiliary uniform variable
$t\in\T$ to split $\rho$ into densities. We then replace $t$ by a
function of the first column.

\smallskip
\noindent\emph{Splitting the density.}
Choose $r>0$ with $r^2<\eps/4$. Take a continuous nonnegative
partition of unity $\alpha_1,\ldots,\alpha_J$ on $G$ subordinate
to finitely many balls of radius $r$ with centers $g_j\in G$.
Define the continuous weights and partial sums
\[
 w_j=M_1(\rho\alpha_j),\qquad s_0=0,\qquad
 s_j=\sum_{k=1}^j w_k,\qquad s_J=1 .
\]
For each $x\in S$ use the intervals $[s_{j-1}(x),s_j(x)]$
of lengths $w_j(x)$ on the circle. To smooth their endpoints,
choose $0<\delta<1/2$ with $8dJ\delta<\eps/4$ and a continuous
nonnegative probability density $\kappa$ supported within distance
$\delta$ of $0$ on $\T$. Set
\[
 \beta_j(x,t)=\int_0^1
 \kappa\big(t-s_{j-1}(x)-u w_j(x)\big)\,du .
\]
This formula stays continuous even at $w_j=0$. It gives
\[
 \int_\T \beta_j(x,t)\,dt=1,\qquad
 w_j(x)\beta_j(x,t)=\int_{s_{j-1}(x)}^{s_j(x)}\kappa(t-v)\,dv,
\]
so $\sum_j w_j(x)\beta_j(x,t)=1$.
Define a continuous density and a continuous matrix-valued function by
\begin{align*}
 H(g,t)&=\rho(g)\sum_j\alpha_j(g)\beta_j(p_1(g),t),\\
 c(x,t)&=\sum_j w_j(x)\beta_j(x,t)g_j .
\end{align*}
For fixed $t$, averaging $H(\cdot,t)$ over $p_1=x$ gives
$\sum_j w_j(x)\beta_j(x,t)=1$. Also $\int_\T H(g,t)\,dt=\rho(g)$
and $|c(x,t)|\le\sqrt d$.

Fix $x$. Outside the $\delta$-neighborhoods of the $J$ endpoints
on $\T$, only the interval containing $t$ can contribute. For its
index $j$ we have $c(x,t)=g_j$, and if $p_1(g)=x$ and $H(g,t)>0$
then $\alpha_j(g)>0$, so $|g-g_j|<r$. The exceptional set of $t$
has length at most $2J\delta$, and everywhere $|g-c(x,t)|^2\le4d$.
Using that $M_1H(\cdot,t)=1$ for each $t$, first averaging over
$p_1=x$ and then over $t$ and $x$, we obtain
\begin{equation}\label{small}
 \int_\T\int_G |g-c(p_1(g),t)|^2H(g,t)\,dm(g)\,dt
 \le r^2+8dJ\delta<\eps/2 .
\end{equation}

\smallskip
\noindent\emph{Replacing the auxiliary variable.}
Choose $\chi$ as in Lemma~\ref{oscillation} so that
\begin{equation}\label{cutoff}
 \max_S\chi<1,\qquad 4d\int_S(1-\chi)\,d\sigma<\eps/4.
\end{equation}
For example $\chi(x)=\min\{1-1/L,L|x\cdot e_1|\}$ works for large
integers $L$ by dominated convergence, as the equator is null.
Set $\lambda=\chi\circ p_1$ and define
\[
 H_n(g)=H(g,t_n(p_1(g))),\qquad c_n(x)=c(x,t_n(x)),
\]
\[
 h_n(g)=(1-\lambda(g))\rho(g)+\lambda(g)H_n(g).
\]
We have $h_n\ge (1-\max_S\chi)\min_G\rho>0$, uniformly in $n$.
Also $M_1h_n=1$, because $\lambda$ and $t_n\circ p_1$ are fixed
on each fiber of $p_1$. For $i\ge2$ Lemma~\ref{oscillation} applied
to $H$ gives $M_i(\lambda H_n)\to M_i(\lambda\rho)$ uniformly.
Hence
\[
 \norm{M(h_n-\rho)}_Y\longrightarrow0,\qquad
 h_n\,m\longrightarrow\rho\,m\ \text{weakly},
\]
where weak convergence follows by using the integral assertion of
that lemma on $f(g)H(g,t)$ for each $f\in C(G)$.

Apply the same integral assertion to
$U(g,t)=|g-c(p_1(g),t)|^2H(g,t)$. Since $0\le\lambda\le1$,
\eqref{small} gives
\[
 \lim_{n\to\infty}\int_G |g-c_n(p_1(g))|^2\lambda(g)H_n(g)\,dm(g)
 =\int_G\lambda\overline U\,dm<\eps/2 .
\]
The part of the error coming from $(1-\lambda)\rho$ is at most
$4d\int_S(1-\chi)\,d\sigma<\eps/4$ by $M_1\rho=1$ and \eqref{cutoff}.

\smallskip
\noindent\emph{Restoring exact marginals.}
By Lemma~\ref{correction} there exist $q_n\in C(G)$ with
$Mq_n=M(h_n-\rho)$ and $\norm{q_n}_\infty\to0$.
For large $n$, $(h_n-q_n)m$ is positive and has every marginal
equal to $\sigma$, hence is a probability in $\cP$. It converges
weakly to $\rho\,m$. The correction changes the mean square error
for $c_n$ by at most $4d\norm{q_n}_\infty$, so the corrected laws
belong to $\mathcal U_\eps$ for all sufficiently large $n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{frames}]
The space $\cP$ is a nonempty closed subset of the compact metrizable
space of probabilities on $G$ with the weak topology. By
Lemma~\ref{density} and the Baire category theorem,
$\bigcap_{k\ge1}\mathcal U_{2^{-k}}$ is a dense $G_\delta$ in $\cP$.
For a law $\nu$ in this intersection choose continuous functions
$c_k$ with errors less than $2^{-k}$. Then
\[
 \int_G\sum_{k\ge1}|g-c_k(p_1(g))|^2\,d\nu(g)<\infty .
\]
Thus $c_k(p_1(g))\to g$ for $\nu$-almost every $g$. Define $s(x)$
to be the limit of $c_k(x)$ when this limit exists and lies in $G$,
and the identity matrix otherwise. This is Borel by the Cauchy
criterion and closedness of $G$. Hence $\nu$ is a graph over the
first column. Conversely, for a graph law, approximate its Borel
map $s$ in $L^2(\sigma)$ by continuous matrix-valued maps, possible
by regularity of $\sigma$ and density of continuous functions.
Since $(p_1)_\#\nu=\sigma$, the law belongs to every
$\mathcal U_{2^{-k}}$.
\end{proof}

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed the proof and drafted the
manuscript. No independent human peer review is claimed.

\end{document}